\documentclass[11pt,a4paper]{amsart}
\usepackage[hmargin=27mm,vmargin=26mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage{amssymb,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Gromov's Conjecture 42 on infinitesimal inversion of metric induction},pdfauthor={Adam Betka}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\tr}{tr}
\newcommand{\R}{\mathbb R}
\newcommand{\id}{\mathrm{id}}
\title[Gromov's Conjecture 42 on metric induction]{Gromov's Conjecture 42 on infinitesimal inversion\\ of metric induction}
\author{Adam Betka}
\date{}
\begin{document}
\begin{abstract}
We prove Gromov's Conjecture~42 on infinitesimal inversion of metric induction. Let $M$ and $N$ be smooth manifolds of dimensions $n$ and $q$, respectively, and let $h$ be a smooth pseudo-Riemannian metric on $N$. If $q>n(n+1)/2$, the linearization of $f\mapsto f^*h$ admits a differential right inverse on a strong Whitney open dense subset of $C^\infty(M,N)$. Its coefficients depend smoothly on a finite jet of $f$. The main point is to estimate the codimension of the exceptional jets with $h$ held fixed.
\end{abstract}
\maketitle
\section{Introduction}
Given a smooth map $f:M\to N$, is it possible to vary $f$ so as to obtain a prescribed infinitesimal change in the form it induces on $M$? If in addition one asks that the variation at $x$ depend only on data in an arbitrarily small neighborhood of $x$, one is led to a question raised by Gromov \cite[\S3.6.2]{G}.

In what follows $M$ and $N$ are smooth Hausdorff manifolds without boundary, with countable bases, of dimensions $n$ and $q$, respectively. We put $s=n(n+1)/2$, write $\Phi(f)=f^*h$ and give $C^\infty(M,N)$ the strong Whitney topology.
\begin{theorem}\label{main}
If $q>s$, there are an open dense set $\mathcal U\subset C^\infty(M,N)$ and a differential operator $\mathcal R$ of finite order in each argument such that
\[
  D\Phi_f\,\mathcal R(f,g)=g\qquad (f\in\mathcal U,\quad g\in C^\infty(M,S^2T^*M)).
\]
Here $\mathcal R(f,g)$ is a smooth section of $f^*TN$. In local coordinates it is linear in the jet of $g$, with coefficients smooth on an open set containing the jets of the maps in $\mathcal U$.
\end{theorem}

For a free map one obtains such an inverse by solving at each point a linear system in which $n+s$ vectors in $\R^q$ are required to be independent. For $s<q<s+n$ this is impossible even in Euclidean space. For an inversion theorem under a full second rank hypothesis in a restricted range of dimensions, see De Leo \cite[Theorem~7]{D}.

To see the difficulty in passing to a general metric, observe that in a coordinate neighborhood of $f(x)$ we may differentiate the equations as often as we please, but that all derivatives of the Christoffel symbols at $f(x)$ are prescribed. We shall see that varying the derivatives of $f$ of positive order alone gives $n+1$ independent conditions on the exceptional jets, so that no assumption on the derivatives of the curvature is needed.

It is useful to explain here why we pass to the adjoint equations. If, by differentiating these equations, we can recover the unknown at a point, then by transposition we obtain just the inverse we seek. Now even if a formula is valid in a dense open set of jets, there is no reason for the jet of a typical map to remain in this set. It is enough, however, that the set where all the formulae fail have codimension greater than $n$.

There are two cases to consider. If a nonzero characteristic direction persists, the freedom in the higher derivatives of $f$ leads to a contradiction. The difficulty is that we may be left with a system of finite rank, in which case there are no such characteristics. In \S5 we show how to obtain one by passing to a limit in a suitably chosen basis.

We outline the proof and refer to the Lean~4 formalization \cite{B} for details, including local openness and short-time lifting at fixed induced form. We assume $n>0$, as the zero operator suffices when $n=0$.

\section{The adjoint equations}
In local coordinates put $U_i=\partial_i f$, $H_{ij}=\partial_i\partial_j f+\Gamma(f)(U_i,U_j)$ and $w=h(f)V$, where $\Gamma$ denotes the Levi-Civita connection of $h$. By compatibility of the connection with the metric we have
\[
 (D\Phi_f V)_{ij}=\partial_i(U_j\cdot w)+\partial_j(U_i\cdot w)-2H_{ij}\cdot w .
\]
Thus, if we pair a symmetric form with a symmetric tensor density $y$ by summing over all ordered pairs of indices, then $D\Phi_f V=-2E^*w$, where
\begin{equation}\label{adj}
 E_r y=\sum_{i,j=1}^n(H^r_{ij}y_{ij}+U^r_j\partial_i y_{ij}),\qquad 1\le r\le q .
\end{equation}
Let $R$ be the polynomial ring over $\R$ in formal map jets and connection jets, with commuting total derivatives $D_i$ acting by shifts on map jets and by the chain rule on connection jets.

Consider the free $R$-module with one generator for each derivative of each of the $s$ components of $y$, and denote the generators of order zero by $e_\sigma$. Differentiation of a row in this module gives an operator $L_i$ which acts by $D_i$ on the coefficients and by a shift on the generators. Let $W_0$ be the submodule generated by the rows of \eqref{adj} and all their derivatives. For any submodule $W$ we put
\[
 A(W)=\{a\in R:ae_\sigma\in W\ \text{for all }\sigma\},\qquad I=A(W_0).
\]
\begin{lemma}\label{codim}
For each prime ideal $P\supseteq I$ there are $F_1,\ldots,F_{n+1}\in P$ and variables $t_1,\ldots,t_{n+1}$ corresponding to derivatives of the map of positive order such that
\[
 \partial_{t_j}F_i\in P\quad(i<j),\qquad \partial_{t_i}F_i\notin P .
\]
\end{lemma}

To deduce Theorem~\ref{main}, observe first that for fixed $F_i,t_j$ the set of primes for which the indicated conditions hold is open in the constructible topology. Together with the sets $\{P:a\notin P\}$, $a\in I$, these sets cover $\operatorname{Spec}R$. Take a finite subcover and let $b$ be the sum of squares of the finitely many $a$ so obtained. At any real point at which $b=0$ all these $a$ vanish, so that one of the selected systems applies.

By definition of $I$ there is a matrix $B$ of differential operators such that $BE=b\,\id$. Taking adjoints we see that, wherever $b\ne0$, we may take
\[
 V=-\tfrac12 h(f)^{-1}B^*(g/b).
\]
It is worth pointing out that $B^*$ acts on the quotient, so that in general derivatives of $1/b$ also occur. Since only finitely many rows enter in the expression for each $be_\sigma$, there is a bound for both orders in the formula independent of $f$ and $g$. It remains to see that $b$ can be kept different from zero at all points simultaneously. For this purpose it suffices to vary the map by polynomials times a cutoff which is identically one on a smaller coordinate ball. At each point in this ball the parameters give arbitrary variations in the finite jet. Since the variables $t_j$ have positive order, the triangular minor remains nonsingular after substitution of the prescribed connection. Thus each exceptional piece has codimension at least $n+1$ in the space of points and parameters, and its projection to parameter space has measure zero.

\newpage
For a noncompact source it is convenient to work in a locally finite family of compact coordinate neighborhoods, each mapped into a target chart. In a basic Whitney neighborhood one controls derivatives up to a common finite order on such pieces, allowing a different positive tolerance on each. Thus the condition that $b$ be nonzero is open, and the perturbations can be made successively so as to preserve the strict inequalities already obtained. More precisely, if $\rho_\alpha$ is a partition of unity subordinate to these neighborhoods and $\mathcal R_\alpha$ is the corresponding local inverse, we set
\[
 V=\sum_\alpha\mathcal R_\alpha(f,\rho_\alpha g).
\]
Each summand can be extended by zero, and on applying $D\Phi_f$ we get $\sum_\alpha\rho_\alpha g=g$. Had we multiplied the local solutions by $\rho_\alpha$ after solving, we would have introduced terms involving $d\rho_\alpha$.

\section{The characteristic directions}
Suppose that the conclusion of Lemma~\ref{codim} fails at $P$. On $R[\zeta_1,\ldots,\zeta_n]$ we use the bracket
\[
 \{F,G\}=\sum_i(\partial_{\zeta_i}F\,D_iG-\partial_{\zeta_i}G\,D_iF).
\]
An ideal is said to be involutive if it is closed under this bracket, and by a normal minor we mean the determinant formed from $s$ rows of the form
\begin{equation}\label{rows}
 y\longmapsto\sum_{r,i,j}(c_r H^r_{ij}+d_r U^r_j\zeta_i)y_{ij},
 \qquad \sum_r c_r U^r_j=0\quad(1\le j\le n),
\end{equation}
where $c,d\in R^q$. The assumption that the relations on $c$ hold identically in $R$ is needed to eliminate derivatives of $y$ before specializing the coefficients.

\begin{lemma}\label{ray}
Let $p:R\to K$ be a homomorphism to a field with $\ker p\subseteq P$. No involutive prime containing the normal minors vanishes over $p$ on a whole line $\zeta=\lambda\xi$ with $\xi\ne0$.
\end{lemma}

Following \cite{B}, choose a valuation ring in $K$ dominating $(R/\ker p)_{P/\ker p}$ and divide $\xi$ by a coordinate with largest absolute value. The point obtained by reduction then lies over $P$ and its direction is nonzero. Among involutive primes lying between the given prime and the prime so obtained choose a maximal one, say $Z$.

The Taylor contraction argument realizes $Z$ as the kernel of a homomorphism obtained by first expanding at the reduced point and then mapping the resulting series ring into a field. For elements in $R$ only horizontal variables occur in this expansion. If they all vanish we have $Z\cap R=P$, and if they do not, we can vary higher derivatives in the Taylor expansion to conclude that the test in Lemma~\ref{codim} still fails at $Z\cap R$. In either case all partial derivatives with respect to map variables of sufficiently high order preserve $Z\cap R$. Otherwise the following construction would give the required triangular matrix.

Indeed, if $F_1,\ldots,F_k$ have already been chosen, it suffices to find in $Z\cap R$ a polynomial whose derivative with respect to a new variable does not belong to $Z\cap R$. Since the earlier polynomials are independent of this variable, the new column has precisely the zeros required in Lemma~\ref{codim}.

It is at this point that the dimension hypothesis enters the degeneration argument in \cite{B}. Since $q>s$ implies $q\ge2n$, there is a normal minor which survives as a polynomial in the symbol variables over this base. A Taylor displacement preserving $Z$ then gives a strict decrease in the nullity of the rows \eqref{rows} at the generic point. This is impossible, since the nullity is positive by the vanishing of the minors and is determined by the prime itself. This proves Lemma~\ref{ray}.

\newpage
\section{Reduction to a system of finite rank}
Choose $W$ maximal among the submodules containing $W_0$, invariant under the $L_i$, and satisfying $A(W)\subseteq P$. The reason that one can take unions along chains is that there are only finitely many $e_\sigma$. Since saturation at any minimal prime over $A(W)$ contained in $P$ is admissible, it follows that $Q=\sqrt{A(W)}$ is prime.

To see that $D_iQ\subseteq Q$, recall that the conormal ideal of the vectors $(D_i a)_i$ modulo $Q$, $a\in Q$, is prime and involutive and contains the normal minors by the conormal calculation in \cite{B}. Put $K=\Frac(R/Q)$. If one of these vectors were nonzero, replacing $a$ by its constant multiples would give a line over $K$, contrary to Lemma~\ref{ray}. Moreover $Q$ is strictly contained in the largest differential ideal of $P$. Indeed this ideal is the kernel of horizontal Taylor expansion at $P$ and still fails the test of Lemma~\ref{codim}, whereas the minimal component argument of \cite{B} gives arbitrarily many independent conditions at $Q$.

Pass to $K$ and filter the row module modulo the prolonged equations by differential order in $y$. By involutivity for the order filtration, the annihilator in $K[\zeta]$ of the associated graded module has involutive radical, whose contraction contains all normal minors. If some $\zeta_i$ did not belong to this radical, homogeneity would give a nonzero line in the support. A minimal prime over the contraction contained in the ideal of this line is involutive, in contradiction with Lemma~\ref{ray}.

Thus all monomials of sufficiently high degree annihilate the graded module, and on passing to the quotient by $W$ over $K$ we obtain a space of finite dimension $d$. It is nonzero, for some $e_\sigma$ lies outside $W$ and, by maximality and the invariance of $Q$, the annihilator of each nonzero class modulo $W$ is $Q$. In a basis the quotient map $Y$ satisfies, for suitable matrices $A_i$,
\[
 Y(L_i w)=D_iY(w)+A_iY(w).
\]
Write $y_u=Y(L_u e_\sigma)$ for a word $u$ in the indices of prolongation, suppressing $\sigma$, so that these vectors span $K^d$.

Now if $J$ is a differential prime with $Q\subsetneq J\subseteq P$, adjoining all $J$-multiples of rows to $W$ gives a strictly larger invariant module. By maximality it admits a multiplier outside $P$, and differentiation shows that some power of this multiplier works for any given word. For a valuation centered at $J$ this multiplier is a unit. It follows that if a linear functional is integral on all $y_u$, its reduction vanishes on each of them, since the terms with coefficients in $J$ disappear on reduction.

Clear denominators in the $A_i$, the $y_\varnothing$ and the reciprocal of one nonzero coordinate, obtaining $f_0\notin Q$. Then $f_0\in J$, for otherwise all the coordinates lie in the differential local ring at $J/Q$ and one is a unit, contrary to what was just proved for a valuation dominating this ring. Choose $J$ minimal among differential primes containing $Q+(f_0)$ inside the differential core of $P$. The construction in \cite{B} gives a differential point centered at $J$ whose kernel contains $Q$ and avoids $f_0$, hence is precisely $Q$. The resulting valuation on $K$ satisfies $|D_i x|\le |x|$, an inequality which persists on passing to an algebraic closure.

\newpage
\section{The limiting system}
Choose $N\ge d$ so that the words of length less than $N$ span. For $0<|t|\le1$ set $Z_u=t^{|u|}y_u$ and choose $|t|$ as large as possible subject to the requirement that in some basis chosen from the $Z_u$ with $|u|<N$ every $Z_u$ with $|u|=N$ be integral. This maximum is attained, since for each basis the inequalities involve only positive exponents $N-|u|$. Taking a basis of maximal determinant makes the shorter columns integral as well.

If $A_i$ now denotes the matrix in this basis and $B_i=tA_i$, applying the formula
\[
 Z_{iu}=tD_iZ_u+B_iZ_u-|u|(D_it)Z_u
\]
to the basis columns shows that the $B_i$ are integral, and hence so are all the $Z_u$. We must have $0<|t|<1$, for otherwise the coordinate functionals would contradict the conclusion in $\S4$. By maximality at least one column with $|u|=N$ has nonzero reduction.

Denoting reduction by a bar and the induced derivations by $\delta_i$, put $C_i=\overline{B_i}$ and $a_i=D_it/t$. Commutation of the prolongations gives
\[
 [B_i,B_j]=tO_{ij},\qquad O_{ij}=D_jB_i-a_jB_i-D_iB_j+a_iB_j .
\]
We see that the $C_i$ commute and that $\overline{Z_{iu}}=C_i\overline{Z_u}$. There is a common left eigenvector $v$ for which the eigenvalues $\xi_i$ are not all zero, for otherwise the $C_i$ would be simultaneously strictly triangular and every product with $d$ factors would vanish.

Expanding $[B_i^{m+1},B_j]$, multiplying by $B_j^b$ and taking the trace, we obtain after division by $t$ and reduction
\[
 \tr(C_i^m C_j^b\overline{O_{ij}})=0\qquad(m,b\ge0).
\]
It follows that the same identity holds for the two spectral projections associated to $\xi_i,\xi_j$, whose product $E$ is an idempotent with nonzero trace since $vE=v$. Differentiating $E^2=E$ gives $\tr((\delta E)X)=0$ whenever $X$ commutes with $E$. Hence, on differentiating $\tr(EC_i)=\xi_i\tr E$, we find
\[
 \delta_i\xi_j-\delta_j\xi_i=\overline{a_i}\xi_j-\overline{a_j}\xi_i.
\]
This is precisely the integrability condition which makes the ideal of the line through $\xi$ over the residue point involutive. Pairing $v$ with the reduced columns of order zero gives a nonzero symmetric array, since otherwise $v$ would kill every column. To obtain the symbol terms in \eqref{rows} one multiplies \eqref{adj} by $t$ before reducing, whereas in the combinations with coefficients $c_r$ the derivatives cancel and one reduces directly. Thus this array annihilates \eqref{rows} on the whole line, contradicting Lemma~\ref{ray} since $J\subseteq P$. This proves Theorem~\ref{main}. \hfill\qedsymbol

\section*{Use of artificial intelligence}
The author directed the development of the proofs and obtained the results presented here with the assistance of Astra~6.3.

\end{document}